\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\renewcommand{\S}{{\fontencoding{OMS}\fontfamily{cmsy}\selectfont\char120}}
\definecolor{sea}{RGB}{0,94,105}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newcommand{\slot}{\textcolor{sea}}
\newcommand{\ee}{\mathrm e}
\newcommand{\cost}{\mathcal W}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\title{Covering the branch points of a forest\\[3pt]\large Tur\'an systems in growing uniformity}
\author{Matthew Teschke}
\pdftrailerid{}
\date{January 3, 2027}
\begin{document}
\maketitle
\begin{abstract}
How few $r$-sets suffice to put one inside every large set?
Write $t(k,r)$ for the minimum limiting density when the sets to be hit have size $k$.
We prove that Sidorenko's normalized constant
$A_r=\inf_{k\ge r}(k-1)^{r-1}t(k,r)/r!$ satisfies
\[
 A_r\le\ln r+\ln\ln r+3\quad(r\ge3),\qquad A_r\le\ln r+\ln\ln r+2\quad(r\ge81).
\]
As $r\to\infty$ we obtain $A_r\le\ln r+\ln\ln r+2-\ln2+o(1)$. The factor-$r$ saving compares upper estimates for the infimum $A_r$ obtained at different target sizes $k$.
We organize vertices as leaves. Each extra leaf of an independent set in an occupied tree forces a new binary branch. A cover of roughly half the original uniformity can therefore control all these extra leaves. The same transfer with affine hyperplanes gives $8!A_8<114014$.
\end{abstract}

\section{The scale of the problem}
An $r$-graph covers the $k$-sets if each contains an edge. Let $T(N,k,r)$ be the minimum number of edges on $N$ vertices. Restriction to a uniformly random smaller population preserves covering and preserves density in expectation. Hence the minimum density increases weakly to a limit
\[
 t(k,r)=\lim_{N\to\infty}T(N,k,r)/\binom Nr=1-\pi(K_k^{(r)}).
\]
Here $\pi(F)$ is the limiting maximum density of an $F$-free graph of the same uniformity. Complementation gives the identity. We use
$c_r=r!A_r$ and write $h=k-1$ for the allowed independence number.
Sidorenko \cite[\S1]{problem} showed that
$A_r=\lim_{k\to\infty}(k-1)^{r-1}t(k,r)/r!$.
Indeed, fix $h\ge r-1$ and take $d=\floor{(k-1)/h}$ equal disjoint copies of an optimal cover for $h+1$. Independence is at most $dh$ and the limiting density is $d^{1-r}t(h+1,r)$. Since $(k-1)/d\to h$, taking the infimum over $h$ bounds the limsup by $A_r$. The reverse bound holds termwise.

\begin{thm}[Growing uniformity]\label{main}
\[A_r\le\ln r+\ln\ln r+3\quad(r\ge3),\qquad A_r\le\ln r+\ln\ln r+2\quad(r\ge81).\]

\end{thm}
Here $A_r$ is $t_*(r)$ in \cite{problem}. Whether it stays bounded
(Problem 9.2 there) remains open to our knowledge.

\newpage
\noindent\textbf{Comparison.}
Take $k=\lceil r^2\ln r\rceil$ and $R=k-r$. Sidorenko \cite{sid}
and Liu--Pikhurko \cite[Theorem 2(i)]{lp} give
$\binom kr t(k,r)\le(1+o(1))R\ln\binom kr$ in this range.
The multiplier taking the left side to a candidate for $A_r$ is
$(k-1)^{r-1}/(k)_r\sim1/k$, since $(k)_r=k(k-1)\cdots(k-r+1)$
is $k^r(1+O(r^2/k))$. With $R\sim k$ and
$\ln\binom kr\le r\ln(\ee k/r)$ this gives $(1+o(1))r\ln r$
as an upper estimate. For the logarithmic bound a random seed controls occupied trees and a lower-rank cover controls repetitions. Feeding the estimate back into the slots improves the additive constant.

\paragraph{Relation to earlier work.}
Teschke \cite[\S2, pp.~4--8]{tree} introduced the forest blow-up of a seed, the occupied-leaf identity, repeated-leaf correction and antichain slots. Lemma~2.1 there uses all $q$-tuples for $r=2q$. The rank-five argument already uses parent-first random assignment, strip peeling, omission of the largest remainder and the integral below. Here we allow arbitrary auxiliary covers inside slots, prove an estimate in every rank using the shallowest refinement, and choose seeds for growing rank.

\section{Four forks in one slot}
First imagine that a seed graph controls how many trees a set can visit.
We still have to charge for every additional leaf it visits. Split a tree into a thin strip and a remainder, repeat on the remainder, then bisect the strips.
The resulting subtrees are laminar, meaning that two are nested or disjoint.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(390,110)
\put(46,96){\circle*{4}}\put(46,96){\line(-1,-1){32}}\put(46,96){\line(1,-1){32}}
\put(78,64){\circle*{4}}\put(78,64){\line(-1,-1){26}}\put(78,64){\line(1,-1){26}}
\put(14,64){\line(-1,-2){12}}\put(14,64){\line(1,-2){12}}
\put(1,25){\small strip}\put(49,24){\small strip}\put(89,24){\small remainder}
\put(55,94){\small peel}\put(88,65){\small peel}
\put(0,3){\small Bisect inside each strip}
\multiput(187,80)(52,0){4}{\put(0,0){\line(-1,-2){14}}\put(0,0){\line(1,-2){14}}\circle*{4}}
\put(183,89){$P$}\put(235,89){$Q$}\put(287,89){$U$}\put(339,89){$V$}
\multiput(173,52)(52,0){4}{\circle*{5}}
\multiput(253,52)(52,0){3}{\circle*{5}}
\put(201,52){\slot{\circle{9}}}
\put(172,27){\small \slot{Omit} the open circle for $PQ$ (odd rank)}
\put(172,3){\small Pair $P,Q$ and pair $U,V$}
\end{picture}
\end{center}
Call an internal node a fork, active when both children contain selected leaves.
For $r=4$ place four disjoint forks in one group (a slot).
Keep all four children of each matched pair $PQ,UV$, requiring a vertex under each child. Every triple contains a matched pair, so at most two forks can be active in an independent set. Using all six pairs would allow only one. For equal child masses the cost falls by two thirds.

For $r=3$ the same matching works after dropping one child per pair.
If $P,Q$ in distinct trees peel strips of mass $1/4$ with remainders $3/4,1/2$, dropping the first remainder costs $1/32$ in mass product, versus $3/64$ for the second.
Disjointness matters even at rank four. A fork and its child can both be active on just three leaves, too few to witness a four-edge.

\newpage
\section{Transferring a cover to the forks}
We randomize the grouping so that a specified collection of forks rarely meets.
Inside each group a smaller cover thins the collection further. We first check that every realization controls independence, then average its cost.

\begin{thm}[Forest transfer]\label{trans}
Let $r\ge3$, $s=\lceil r/2\rceil$. Suppose an $r$-graph on $n\ge1$ points has $m$ edges and independence number at most an integer $a$. For every real $x>0$,
\begin{equation}
 A_r\le\frac{(a+x)^{r-1}}{n^r}
 \left[m+\left(\frac n2\right)^s A_s\frac{2s}{r x^{s-1}}\right].
\end{equation}
\end{thm}
Here $x$ buys extra independent leaves per copy. Increasing it makes a joint slot assignment cheaper while enlarging the normalization.

\paragraph{Building the forest.}
Fix an integer $h\ge s-1$. For large integers $L$ take $M=L^2$ disjoint copies of the seed, one root of unit mass per point. In each root peel off $L-1$ strips of mass $1/L$, leaving a final equal strip. Refine every strip by $L$ levels of equal bisection. Put $B=\lceil xM/h\rceil$.
In parent-first order assign each fork uniformly to one of the $B$ slots unused by its ancestors. There are fewer than $2L$ ancestors and eventually $B>2L$.
In each slot map the forks by a uniform random injection into a minimum $s$-cover of the $(h+1)$-sets on more points than the entire forest.
Call $s$ forks routed if they share a slot and their images form an edge.

\begin{lem}[Routing probability]
Any specified $s$ distinct forks are routed with probability at most
$t(h+1,s)(B-2L)^{1-s}$.
\end{lem}
\begin{proof}
After the first assignment, condition on the full history before each subsequent assignment. The chance of hitting the first slot is at most $1/(B-2L)$, possibly zero. Given the slots, the image set is uniform when all slots agree. Its edge probability is bounded by the limiting density by restriction.
\end{proof}

\paragraph{Edges on the leaves.}
Replace each leaf by an equal large class. Take every $r$-set repeating a class and every transversal of the roots of a seed edge.
For each routed family take all transversals of its $2s$ child subtrees with the following adjustment for odd $r$. Omit the largest peel remainder if any peel occurs. Otherwise omit the right child of a shallowest refinement fork. Fix ties in advance.

\begin{lem}[Counting branches]
The independence number is at most $H=aM+hB$.
\end{lem}
\begin{proof}
An independent set of size at least $r$ uses distinct leaves and visits at most $a$ roots per copy. Prune away unvisited paths. If the pruned forest has $b$ roots, $v$ unary nodes, $w$ active forks and $\ell$ leaves, counting edges gives
$v+2w=v+w+\ell-b$. Thus $\ell=b+w$.
Forks in one slot have disjoint subtrees. A routed family of active forks would therefore supply an edge, even with an omission. Each slot has at most $h$ active forks. Smaller sets satisfy the bound for large $L$.
\end{proof}

\newpage
\section{Paying for the omitted child}
The cost of a transversal is proportional to a product of masses. Dropping a child divides by its mass, so tiny children could be expensive. We isolate the peels that carry the main term and bound the remaining cost by depth.

Write $D=nM$. Give a fork weight equal to the product of its child masses.
Let $\cost$ sum the products of $s$ fork weights over unordered distinct forks, divided in odd rank by the omitted mass. Include even impossible slot assignments for this upper estimate.

\begin{lem}[Mass estimate]
As $L\to\infty$,
$\displaystyle \cost\le\frac{D^s}{s!}\left(\frac{2s}{r\,2^s}+o(1)\right)$.
\end{lem}
\begin{proof}
Twice a weight equals the parent square minus both child squares.
Telescoping gives $(1-1/(L2^L))/2$ per root. Taking the $s$th power of the total and dividing by $s!$ proves the even case.

For $r=2s-1$ first take only peels. A remainder $z=j/L$,
$1\le j<L$, gives weight $z/L$. Allow repetitions in the ordered sum and divide by $s!$. After removing the factor $D^s/s!$, the sum tends by Riemann integration to
\[
 \int_{[0,1]^s}\frac{\prod_i z_i}{\max_i z_i}\,dz
 =s\int_0^1 (z^2/2)^{s-1}\,dz
 =\frac{2s}{r\,2^s}.
\]
The integrand extends by zero at the origin since $s\ge2$. The middle expression fixes which coordinate is largest and integrates all others up to it.

In a mixed family mark the peel whose remainder is omitted. Its adjusted weight sums to at most one per root. At least one other position is a refinement, with total weight per root at most $1/(2L)$ by telescoping inside strips. Summing over positions costs $O_s(D^s/L)$.

For refinements alone mark the shallowest chosen fork, at depth $j$ from the strip tops. At this depth its adjusted weight sums to $1/2$ per root. Each other position has weight sum at most $2^{-j}/(2L)$ per root over depths at least $j$, by telescoping. Summing the geometric series costs $O_s(D^s L^{1-s})$. This explains the shallowest-first convention even for $s=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{trans}]
Hold the forest fixed and let the class sizes tend to infinity. Sampling without replacement then gives the same limiting leaf probabilities as independent draws with probabilities proportional to mass. Repeated leaves cost at most
$\binom r2/(DL2^L)$. Each transversal costs $r!$ times the product of the required masses divided by $D^r$.
Some realization costs at most the average, so
\[
 A_r\le \frac{H^{r-1}}{r!}\frac{\binom r2}{DL2^L}
 +\frac{H^{r-1}}{D^r}
 \left[mM+t(h+1,s)(B-2L)^{1-s}\cost\right].
\]
Let $L$ tend to infinity. The first term is $O(L^{2r-5}2^{-L})$, $H/M\to a+x$ and
$(B-2L)/M\to x/h$. The mass estimate gives (1) with
$h^{s-1}t(h+1,s)/s!$ in place of $A_s$. Take the infimum over $h$.
\end{proof}

\newpage
\section{Random seeds and the effective bound}
We want the seed to be sparse while the forest pays very little for extra leaves.
For each seed we first take the class-size and forest limits of Theorem~\ref{trans}, in that order. Only then do we send $a\to\infty$ at fixed $r,q$.

\begin{lem}[Seed cost]
For integers $r\ge3$ and $q\ge1$ take any $u>0$ and $s=\lceil r/2\rceil$. Then
\[
 A_r\le(1+1/u)^{r-1}
 \left[\ln(\ee q)+\frac{2s}{r}A_s\,2^{-s}u^{s-1}q^{s-r}\right].
\]
\end{lem}
\begin{proof}
For integers $a\ge r$ set $n=qa$, $x=a/u$ and
$p=\binom ar/\binom nr$. Draw
$\lceil(1+\ln\binom na)/p\rceil$ independent uniform $r$-sets.
The expected number of missed $a$-sets is at most $\ee^{-1}$ by
$1-p\le\ee^{-p}$. Delete duplicates in a successful sample.
Covering every $a$-set gives independence number $\le a-1$, hence $\le a$.
In (1) the seed count after removing the common factor is
$m/(a q^r)$. Use $\ln\binom na\le a\ln(\ee q)$ and
$p q^r\to1$ as $a\to\infty$. The other term is independent of $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Write $b=\ln r$ and $D=b+\ln b$. Since $r-s\ge s-1$, the second term in brackets is at most
\[
 (s/r)A_s(u/(2q))^{s-1}.
\]
We prove the first inequality by strong induction. The direct constructions in the next section use only (1) and the seed lemma. They give $A_r<3$ for $3\le r\le8$.
For $r\ge9$ choose $q=\floor{3rb/2}$ and $u=4q/3\ge2(r-1)b$.
Then $\ln(\ee q)\le D+1+\ln(3/2)<D+1+5/12$.

The second term is at most $3/16$. Indeed, for $s=5,6,7,8$ insert
$8/5,3125/1296,3,31/10$, respectively, as upper bounds on $A_s$ in
$(s/(2s-1))A_s(2/3)^{s-1}$. For $s\ge9$ induction gives
$A_s\le(3/2)\ln s+3\le s$ (check at nine and compare derivatives).
With this substitution the product decreases from $256/1377$, since both
$s/(2s-1)$ and $s(2/3)^{s-1}$ decrease.

The multiplier is at most $\exp(1/(2b))\le(1-1/(2b))^{-1}$.
By tangency at two, $\ln b\le b/2+\ln2-1<b/2-3/10$.
Thus $b>54/25$ gives $(D+3)/(2b)\le11/8$.
As $5/12+3/16+11/8<2$, the bracket is at most $(D+3)(1-1/(2b))$, closing the induction.

For $r\ge81$ set $w=D+1$, $q=\floor{23rw/40}$ and
$u=40q/23\ge(r-1)w$. Here $b>35/8$, so $w>25/4$ and $w/b\le11/7$
by monotonicity of $(1+\ln b)/b$ and evaluation at $35/8$.
Hence $\ln(\ee q)\le w+\ln(253/280)<w-1/10$.
For $s\ge41$ the first bound gives $A_s\le(3/2)\ln s+3\le s/4$,
again by derivatives. Since $s(20/23)^{s-1}$ decreases, the second term is at most
$(41/81)(41/4)(20/23)^{40}<1/50$.
Consequently $A_r\le\exp(1/w)(w-2/25)\le w+1$.
Indeed $(1+z)\exp(-z)\ge1-z^2/2$ for $z\ge0$ by differentiation, and $1/(2w)<2/25$.
\end{proof}

\paragraph{Corollary (a second cover).}
As $r\to\infty$, $A_r\le\ln r+\ln\ln r+2-\ln2+o(1)$.
\begin{proof}
Put $b=\ln r$ and $u=rb$. Now $A_s=O(\ln r)$ by Theorem~\ref{main}. Choose
$q=\lceil(u/2)(1+r^{-1/2})\rceil$.
Since $r-s\ge s-1$, the fork term in brackets is at most
$(s/r)A_s(1+r^{-1/2})^{-(s-1)}=o(1)$, since $(s-1)\ln(1+r^{-1/2})\sim\sqrt r/2$.
The seed costs $b+\ln b+1-\ln2+o(1)$ inside the brackets. Expanding $(r-1)\ln(1+1/u)$ gives the multiplier $1+1/b+O(b^{-2})$, adding $1+o(1)$.
\end{proof}

\section{Six small uniformities}
A projective plane supplies the rank-six input for both final rows.
Affine hyperplanes handle seven and eight directly.

\begin{thm}[Small ranks]
The middle column holds unconditionally. The right column assumes
$c_4<15.294625115$ and $c_5<164.24$
from \cite[Theorem A]{tree}. Both columns give $A_r<6$ for $9\le r\le12$.
\begin{center}
\begin{tabular}{r@{\qquad}r@{\qquad}r}
$r$&Self-contained $c_r$&Conditional $c_r$\\\hline
7 & $<14742$ & $<14648$\\
8 & $<114014$ & $<113236$\\
9 & $<2019562$ & $<2000380$\\
10 & $<19559554$ & $<19550635$\\
11 & $<232074370$ & $<232074370$\\
12 & $<2754096888$ & $<2754096888$
\end{tabular}
\end{center}
\end{thm}

\paragraph{First application.}
Complete covers give $c_2\le1$ and $c_3\le4$.
Use the affine seed of \cite[\S2.2]{tree} on $\mathbb F_2^3$ with all zero-sum four-sets. Each triple determines a distinct fourth point, giving $\binom83/4=14$ edges. Among five points two of the ten pairs have the same nonzero sum, since only seven sums are possible. Such pairs are disjoint and form an edge.
Use $(n,a,m)=(8,4,14)$ and $x=7/10$ at four. At five take $(1,1,0)$ with $x=1$.

At six use the thirteen points of $\mathrm{PG}(2,3)$, the one-dimensional subspaces of $\mathbb F_3^3$. Lines are kernels of nonzero linear forms up to scaling. Each line has four points and each point lies on four lines. Any five points contain a collinear triple. Otherwise every line through a chosen point contains exactly two chosen points, so the lines through an outside point partition five points into pairs. A second line covers the remaining two points. Thus every eight-set contains the complement of a union of two distinct lines. Each complement has size six, and the union determines its two lines since any other line meets it in at most two points. Use $(13,7,78)$ and $x=13/8$. Equation (1) gives
\[
 c_4\le27720741/1792000,\quad c_5\le192,\quad c_6\le398827993995/380204032<1049.
\]

\begin{proof}[Proof of Theorem 3]
In $\mathbb F_2^4$ each of the fifteen nonzero linear forms gives two parallel hyperplanes. Any four points span an affine space of dimension at most three, so their complement contains a parallel mate. This gives $(16,11,30)$ at eight. Delete the origin and trim each edge by removing the origin if present and any one point otherwise. Adjoining the origin to an eleven-set shows it contains a trimmed edge. Distinct hyperplanes intersect in at most four points, so we get $(15,10,30)$ at seven. Use $x=98/25$ at seven and $x=27/7$ at eight.

For nine through twelve use $q=20$, $u=30$ in the seed lemma. Even $a=10^6$ suffices. Indeed $p20^r\ge(1-r/a)^r\ge1-r^2/a$, so
\[
 \frac m{a20^r}\le\frac{1+\ln20+2/a}{1-r^2/a}
 <\frac{3999002}{999856}<4.
\]
The exponential series through degree nine at $2999/1000$ exceeds 20.
Appendix A evaluates the resulting bounds.
\end{proof}

\enlargethispage{\baselineskip}
\paragraph{Comparison with specific substitutions.}
Seijo \cite{seijo} gives $t(7,6)\le121/512$ and $t(9,8)\le6325/32768$.
Choose one uniformly random order of the entire vertex set. Include a seven-set if its first six form an edge. The expected seven-density equals the six-density by symmetry. Any eight-set has a covered six-set among its first seven vertices, extendible by the last. Thus the two estimates give
$7^6(121/512)$ and $8^7(6325/32768)$ as bounds, giving $c_7<27804$ and $c_8\le404800$.
Each middle entry also beats every bound from \cite[Proposition 5.1]{gao} of the form
\[
 \frac{2(r+\rho-1)^{r-1}}{1+\binom{\floor{(r+\rho)/2}}{\rho}}
 \qquad(2\le\rho\le r).
\]

\appendix
\section{Exact substitutions}
To reproduce both columns without decimal arithmetic, put
\[
 F_r(C)=\frac{r!(a+x)^{r-1}}{n^r}
 \left[m+\frac{n^s\,2s C}{2^s r s!\,x^{s-1}}\right].
\]
Use $F_r(C)$ at seven and eight. For $9\le r\le12$ replace it by
\[
 r!(31/30)^{r-1}\left[4+\frac{2sC\,30^{s-1}}{r\,s!\,2^s20^{r-s}}\right].
\]
For $s=4,5,6$ take $C$ in order from
$27720741/1792000,192,398827993995/380204032$.
For the conditional column replace only the first two by $15294625115/10^9,16424/100$.
The middle substitutions in rank order are
\[
\begin{gathered}
\frac{37049050397405196260757}{2513253784179687500}\\[3pt]
\frac{46936963903886251}{411677380800}\\[3pt]
\frac{817922504905919}{405000000}\\[3pt]
\frac{4752971556957343657}{243000000000}\\[3pt]
\frac{164668826658944885329001002277}{709551972679680000000}\\[3pt]
\frac{1954174879492634522323018492738511}{709551972679680000000000}.
\end{gathered}
\]
In either column each substitution lies strictly between the printed integer and its predecessor.

\section{Verification scope}
The formal development works directly with covering densities. Its
\texttt{t r h} corresponds to $t(h+1,r)$ here. Lean 4.37.1 checked
the formal proofs, replayed with \texttt{leanchecker}. All public theorem
reports use only standard axioms (propositional extensionality, classical
choice and quotient soundness).

\begin{center}\small\raggedright
\begin{tabular}{@{}p{.34\linewidth}p{.6\linewidth}@{}}
\hline
Formal result & Scope\\\hline
\texttt{minimum}, \texttt{t}, \texttt{A}, \texttt{c} & Definitions and existence of the density limit.\\
\raggedright\texttt{Complete.transfer}, \texttt{Complete.all\_r}, \texttt{Complete.large} & Equation (1) for $r\ge3$ and Theorem~\ref{main} with both effective constants.\\
\texttt{GeometrySeeds} & At six use the translates of $\{0,1,3,9\}$ modulo 13 as lines. At seven and eight use affine hyperplanes.\\
\texttt{Complete.smallInputs} & Geometric and one-point bounds at ranks four to six.\\
\texttt{Complete.ceilings} & All six unconditional ceilings. See also \texttt{Complete.normalized} for $A_r<6$ at ranks nine through twelve.\\
\texttt{Complete.externalColumn} & All six implications under the two stated numerical hypotheses.\\\hline
\end{tabular}
\end{center}
The Lean proof uses a single permutation and finite random seeds, including $a=10^6$ for the last four rows. The second-cover corollary, Sidorenko's limit identity, complementation, the external numerical inputs and literature comparisons are outside Lean.
The Lean~4 formalization, exact-arithmetic checks, and replay instructions are publicly available at \texttt{github.com/Tchotchke/math-companions} (directory \texttt{forest-covers-turan-systems}).

\end{document}